\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[left=28mm,right=28mm,top=27mm,bottom=27mm,headheight=15pt]{geometry}
\usepackage{fancyhdr,tikz}
\definecolor{ink}{HTML}{19344A}
\definecolor{sea}{HTML}{00675F}
\definecolor{rust}{HTML}{A84722}
\usepackage[colorlinks,linkcolor=sea,citecolor=sea,urlcolor=sea]{hyperref}
\hypersetup{pdfauthor={Yu Masumoto},pdftitle={Recovering trees from leaf marginals of uniform independent sets}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\mat}[4]{\begin{pmatrix}#1&#2\\#3&#4\end{pmatrix}}
\newcommand{\sect}[1]{\clearpage\section{#1}}
\begin{document}
{\sffamily\small\color{sea} GRAPH THEORY \quad / \quad EXACT IDENTIFICATION\par}
\bigskip
{\LARGE\bfseries\color{ink}Recovering trees from leaf marginals\\[3pt] of uniform independent sets\par}
\bigskip
{\large\bfseries Yu Masumoto}\quad{\small Independent researcher}\\
{\small\href{https://orcid.org/0009-0009-2981-0852}{ORCID 0009-0009-2981-0852}\quad 31 December 2026}\par
\medskip
\noindent\textbf{Abstract.}
Choose an independent set uniformly from a finite tree and observe membership at labelled leaves. We prove that the exact joint laws on subsets of at most three labels determine the tree up to label-preserving isomorphism, provided there are at least two labels and each candidate has at most two unlabelled leaves. This recovers even the subdivision vertices and all branches outside the labelled span. A determinant ratio identifies chain lengths, and a separation argument for path weights locates the missing branches. The guarantee is sharp. Two nonisomorphic subcubic trees on eleven vertices with three missing leaves agree even in the counts by size for every assignment on their two labels.

\smallskip
\noindent{\small\textbf{MSC 2020.} Primary 05C05. Secondary 05C69, 05C31.}

\section{Statement}
Fix a finite label set $S$, $|S|\ge2$. A candidate is a finite simple connected tree $T$ together with an injection of $S$ into its degree-one vertices. Identify each label with its image. A \emph{missing leaf} is any leaf outside $S$. All other vertices outside $S$ are also unobserved. Choose an independent set uniformly from all independent sets of $T$, including the empty set, and let $X_v$ denote its membership indicators. Define
\[
 \mathcal D_3(T,S)=\big(\operatorname{Law}((X_i)_{i\in U})\big)_{U\subseteq S,\ |U|\le3}.
\]
Equivalently one may give the probabilities of simultaneous occupation for the same subsets, by inclusion--exclusion.

\begin{theorem}\label{main}
If $T,T'$ each have at most two missing leaves and $\mathcal D_3(T,S)=\mathcal D_3(T',S)$, there is an isomorphism $T\to T'$ fixing each label. For every $S$ there are two candidates of the same order and maximum degree three, each with exactly three missing leaves, admitting no such isomorphism but agreeing on the number of independent sets of every size realizing every assignment on $S$.
\end{theorem}

Neither the order nor the total number of independent sets nor the exact number of missing leaves is given. For two labels only a bivariate law is used. The sharp threshold refers to the number of missing leaves in the comparison class. Necessity of third moments for larger label sets is open here. All data are exact.

\clearpage
\phantomsection
\addcontentsline{toc}{section}{Why two is the limit}
{\sffamily\small\color{sea}THE IDEA IN ONE PAGE \quad / \quad UNIFORM INDEPENDENT SETS\par}
\medskip
{\LARGE\color{ink}\bfseries Why the third missing leaf matters\par}
\medskip
Imagine seeing just the green leaves. A snapshot tells us which of them belong to a random set containing no adjacent vertices. We know the exact probabilities for groups of up to three leaves. How much of the invisible tree can we recover?

\paragraph{What a hidden branch communicates.}
Fix the vertex $m$ where the branch joins the visible part. If $m$ is out, the branch is free. If $m$ is in, its neighbour must be out. The rest of the tree sees only the ratio of these two counts (restricted over free). A collision of ratios can therefore hide a change of shape.

\paragraph{Why two suffice.}
Draw all paths between observed leaves. Pairs and triples locate their junctions. Every off-path branch must end in a missing leaf. With just two, the unseen growth can only be a single path, a fork, or two separate paths. Along a path the ratio changes by $f(x)=1/(1+x)$ at each step. Its positive fixed point is $(\sqrt5-1)/2=1/\varphi$, which explains the golden ratio. Successive path ratios alternate about it and converge so fast that even the product of two arm ratios determines their lengths (Section~4).

One must still find \emph{where} branches attach. A determinant ratio reads each chain length and flags interior branches. Reading a flagged chain from its ends locates the attachments. Each flag accounts for a different missing leaf, so two flags leave no spare branch to obscure the ends (Sections~5--6).

\begin{center}
\begin{tikzpicture}[x=.96cm,y=.9cm,line width=.9pt,draw=ink,text=ink,
 dot/.style={circle,fill=ink,inner sep=2.2pt},
 obsnode/.style={circle,fill=sea,inner sep=3.3pt},
 hidden/.style={circle,fill=white,draw=ink,inner sep=2.9pt}]
\foreach \offset/\site/\id/\labeltext in {0/-1/a/{arm 2, step 1},7.65/2/b/{arm 4, step 2}}{
 \begin{scope}[shift={(\offset,0)}]
 \node[font=\small\sffamily\bfseries] at (1,1.63) {(\id) \labeltext};
 \draw (-2,0)--(4,0) (0,0)--(0,1);
 \draw[rust,line width=1.6pt] (\site,0)--(\site,-1.05);
 \draw (\site-.78,-1.95)--(\site,-1.05)--(\site+.78,-1.95);
 \foreach \v in {-1,0,1,2,3} {\node[dot] at (\v,0) {};}
 \node[hidden] at (-2,0) {};
 \node[hidden] at (4,0) {};
 \node[hidden] at (0,1) {};
 \node[dot,label=above right:{$c$}] at (0,0) {};
 \node[dot,fill=rust,inner sep=3pt,label=above:{\color{rust}$r_{\id}$}] at (\site,0) {};
 \node[dot,label=right:{$m$}] at (\site,-1.05) {};
 \node[obsnode,label=below:{$L$}] at (\site-.78,-1.95) {};
 \node[obsnode,label=below:{$R$}] at (\site+.78,-1.95) {};
 \end{scope}
}
\end{tikzpicture}
\par
\smallskip
\begin{minipage}{.94\linewidth}\small
\textbf{Figure 1.} $L,R$ are the only observed vertices. Open circles are the three missing leaves. The subscript of $r$ identifies the attachment in each panel. Steps are counted from $c$. Move the orange edge to a different point of the same eight-vertex tree. In (a) the three degree-three vertices form a path of two edges. In (b) only two of them are adjacent.
\end{minipage}
\end{center}

\paragraph{Why three can fail.}
In both pictures the top tree gives 58 choices when $m$ is out and 42 when it is in. Only the observation $00$ allows $m$ in. Thus $00,01,10,11$ have counts $100,58,58,58$ out of 274 in either tree. Even exact data cannot tell the trees apart. Sections~7--8 explain why the counts agree separately at every size.

\sect{The part beyond latent tree recovery}
The \emph{span} is the minimal subtree containing $S$. Its leaves are precisely $S$. Suppress the degree-two vertices of the span to form $B$, the reduced tree. Each edge of $B$ represents a chain of unknown length. Some vertices along that chain may also have neighbours outside the span.

\paragraph{Latent tree models.}
Choi, Tan, Anandkumar and Willsky \cite[Proposition 3, Lemma 4, Theorem 5]{choi} give additive information distances, sibling grouping and reconstruction from those distances on minimal trees. Their hidden vertices have degree at least three. Chang \cite{chang} established the role of triples in Markov tree reconstruction. For general binary Markov trees, Zwiernik and Smith \cite[Lemma 2.1]{zs} show that suppressing a degree-two vertex leaves the observable model unchanged. Their Theorem 5.4 (see also Corollary 5.5) describes finite ambiguity when the internal degrees are at least three in the nondegenerate forest, and a positive-dimensional fibre when all are at least two with some equal to two. We give a direct derivation for $B$ in Section~3, so no assumption of strictly positive joint cells is needed.

\paragraph{Hard-core inference.}
Srivastava and Wang \cite[Theorems 3.1 and 3.2]{sw} study learning a sparse random graph $G(n,d/n)$ from samples of full independent sets. Their upper bound uses simultaneous occupation to rule out an edge. In our setting only the marked leaves can be observed. In any tree of order greater than two they are already pairwise nonadjacent. The issue is which vertices and edges have no observed endpoint.

\paragraph{Recovering the suppressed structure.}
Removing a component outside the span changes a local weight. With at most two missing leaves, that weight determines what was removed (Section~4). A row and column scaling invariant gives each chain length and detects interior weights (Section~5). Section~6 uses the weights, even when several are unknown, to locate the attachments. These steps exploit the fixed interaction at unit activity. The use of third moments itself is classical.

\paragraph{Failure of uniqueness.}
Rooted substitutions preserving independence polynomials are established tools, as in Wagner and Wang \cite{ww}. In Section~7 the two roots are in one tree and deleting them gives forests with different component orders. Equality of the deleted polynomials suffices. Our example uses a special case of the path equivalence recorded by Beaton, Brown and Cameron \cite[Proposition 2.3]{bbc}. The question addressed here is the exact missing-leaf budget for recovery of the original tree. Neither suppression in the general model nor polynomial substitution establishes the positive result at budget two. We make no priority claim.

\sect{What is identifiable on the reduced tree}
The uniform law factors over edges with interaction $A=\mat1110$ in state order $0,1$. The joint table at an original edge is a positive row and column scaling of $A$, normalized to sum to one. Correlations therefore have magnitude strictly between zero and one. Conditional independence on deleting a separating vertex and linearity of conditional means in a binary variable imply that correlations multiply along paths.

Write $\rho$ for Pearson correlation. Root at a marked leaf $o$. For other leaves $i,j$ the score
\[
 \rho_{oi}\rho_{oj}/\rho_{ij}=\rho_{ov}^2
\]
is determined by their last common ancestor $v$ in this rooting. The maximum identifies the first branch: pairs in distinct downward directions attain the maximum, and pairs in the same direction have a strictly smaller score. Recurse within each nonsingleton group using the same $o$. This gives $B$ including multifurcations. With two leaves $B$ consists of one edge.

Let $v$ be a branch. Choose $i,j,k$ in three distinct directions at $v$. Put $p_v=\Pr(X_v=1)$, $V_v=p_v(1-p_v)$ and $b_i=E(X_i\mid X_v=1)-E(X_i\mid X_v=0)$, and similarly for the others. Write $c_{ij}$ for signed covariance and $m_{ijk}$ for the centered third moment. Conditional independence gives
\[
 c_{ij}=V_v b_i b_j,\qquad
 m_{ijk}=V_v(1-2p_v)b_i b_j b_k,\qquad
 \frac{m_{ijk}^2}{c_{ij}c_{jk}c_{ki}}=\frac1{V_v}-4 .
\]
Every $p_v$ lies strictly between zero and one half. Indeed, removing $v$ from a set containing it is injective and misses a set containing a neighbour. This selects the smaller root, fixes the latent state labels and gives $b_i=m_{ijk}/((1-2p_v)c_{jk})$. All required denominators are nonzero. For adjacent $u,v$ of $B$ use probes in directions away from that edge at the two ends. Their covariance divided by the corresponding slopes gives $\Cov(X_u,X_v)$, by separation. At a marked endpoint use the endpoint itself and slope one. Thus the joint table $J_{uv}$ at every reduced edge is determined.

We also know the ratio $H_v$ of the probabilities on $B$ of the singleton $v$ and the empty set. The marginal law on $B$ is a tree law by summation, so
\[
 H_v=\left(\frac{1-p_v}{p_v}\right)^{\deg_B(v)-1}
       \prod_{u\sim_B v}\frac{J_{vu}(1,0)}{J_{vu}(0,0)} .
\]
This follows by conditioning on $v$ and factoring over its incident sides. No division by the probability of adjacent occupied vertices is needed.

\sect{Possible attachments at one vertex}
At a vertex of the span let $z$ be the ratio of the contribution of all components hanging off the span when this vertex is in to their contribution when it is out. Every component outside the span is joined to it by exactly one edge and contains a missing leaf. A site with no attachment has $z=1$. Write
\[
 f(x)=1/(1+x),\qquad \alpha=(\sqrt5-1)/2,\qquad u_t=f^t(1),\quad t\ge1 .
\]
Here powers of $f$ mean iteration. A single path of $t$ new vertices has ratio $u_t$ by conditioning on its first vertex. These values lie in $[1/2,2/3]$.

\begin{lemma}
At one site, $z$ determines the entire attachment if it contains at most two missing leaves. Every nonempty such attachment has $1/4\le z\le4/5$.
\end{lemma}
\begin{proof}
With two leaves the only possibility is a stem of $s\ge0$ edges from the site to a split and arms of lengths $t,j\ge1$. The split can be at the site. The ratio is $f^s(u_t u_j)$. The base $u_t u_j$ is in $[1/4,4/9]$. Its first iterate is at most $4/5$, and all positive iterates are strictly above $1/2$. For one path, the corresponding base is $1/2$ with $t-1$ iterations. Thus strip $f$ by $x\mapsto1/x-1$ while $1/2<x<1$. The stopping value and step count distinguish the cases.

To see that a product identifies its two arms, put $e_t=\log(u_t/\alpha)$. These errors alternate in sign, are nonzero, and satisfy $|e_{t+1}|\le(2/5)|e_t|$ by logarithmic differentiation of $f$ on $[1/2,2/3]$. If two sums of two errors agree, cancel any common index. Suppose the smallest remaining index is $t$ on one side. Its side has the sign of $e_t$ and magnitude at least $3|e_t|/5$, even allowing the other term to have opposite sign. On the other side any term of matching sign has index at least $t+2$, giving at most $2(2/5)^2|e_t|$ in that direction. This is impossible.
\end{proof}

In the law on $B$, each retained vertex contributes its own $z$ if selected. Each chain contributes its matrix
\[
 M=A D_1 A D_2\cdots D_{\ell-1} A,\qquad D_i=\diag(1,z_i),
\]
where $z_i$ denotes the actual site ratio at interior position $i$, and $\ell$ is the number of edges. Empty products give $M=A$ for $\ell=1$. Scalars independent of the observed assignment have been omitted.

\sect{Reading the lengths before the attachments}
For a chain use the observable
\[
 R=\frac{J_{01}J_{10}}{|\det J|}=\frac{M_{01}M_{10}}{|\det M|}.
\]
The equality follows since the rest of the tree gives row and column factors. The determinant sign is $(-1)^\ell$. Write $F_0=0,F_1=1$ for the Fibonacci convention.

\begin{lemma}
For each reduced edge,
\[
 F_\ell^2\le R<F_{\ell+2}^2 .
\]
Equality on the left holds exactly when the interior of the chain has no attachment.
\end{lemma}
\begin{proof}
Without an attachment $M=A^\ell$, with both off-diagonal entries $F_\ell$. In general each off-diagonal entry divided by $F_\ell$ is the expectation of $\prod_i z_i^{X_i}$ for a uniform independent set on the bare chain conditioned on the indicated endpoint bits. Under either conditioning, deletion shows that each interior occupation probability is at most $1/2$. For each site it is strictly smaller under at least one conditioning. In fact an occupied endpoint may force it out. Otherwise an available neighbour may be selected instead. For an interior site next to an endpoint choose that endpoint occupied, and for other sites both neighbours are interior, with at most one forced out by the unique occupied endpoint.

By convexity of the exponential each expectation is at least $\prod_i z_i^{E X_i}$. Multiplying the two bounds gives at least $\prod_i z_i=|\det M|$, strictly if any $z_i<1$. Conversely both expectations are at most one and $\prod_i z_i\ge1/4$ by the two-leaf budget. For $\ell\ge2$, $F_{\ell+2}>2F_\ell$. The single-edge case follows directly.
\end{proof}

Thus the parity and interval recover $\ell$. Call an edge marked for repair if the lower bound is strict. This marking concerns the interior only. The formula for singleton odds reads
\[
 H_v=z_v\prod_{e\ni v}\frac{(M_e)_{10}}{(M_e)_{00}},
\]
with matrices oriented out of $v$. If no incident edge needs repair, it determines the site ratio $z_v$ directly. In particular, if there are no repairs, the proof is complete by the previous lemma on attachments.

\sect{Locating missing leaves}
\paragraph{One edge needing repair.}
Divide $H_v$ at both ends by the known factors for the other incident chains. This gives the two off-diagonal entries relative to entry $00$ of
\[
 N=\diag(1,z_{\rm left})M\diag(1,z_{\rm right}).
\]
The fourth entry relative to $00$ follows from $J_{00}J_{11}/(J_{01}J_{10})$. Hence $N$ is known up to scale. Include the endpoint sites when searching for attachments.

Apply $N$ to $(1,3/5)^{\mathsf T}$ and take the second coordinate divided by the first. A factor $A$ acts on this ratio by $f$, while $\diag(1,z)$ multiplies it by $z$. Let $a$ be the distance to the first nonempty site from the left. We claim that the output is $f^a(q)$ with
\[
 q\in I=[1/8,13/25].
\]
Indeed $f$ preserves $[3/5,5/8]$. At a single site the new ratio is therefore between $3/20$ and $1/2$. For two sites each weight lies in $[1/2,2/3]$. Just after the rightmost weight the ratio lies in $[3/10,5/12]$. Iteration until the other weight stays in $[3/10,10/13]$, another invariant interval. The left weight thus gives $3/20\le q\le20/39<13/25$.

Now $f$ maps $[1/8,8/9]$ into $[9/17,8/9]$, which is disjoint from $I$. Thus no positive iterate of a point of $I$ returns to $I$. Since $f$ is injective, strip iterations by $x\mapsto 1/x-1$ until the first hit on $I$. This recovers $a$ using rational arithmetic. Apply the same test to $N^{\mathsf T}$ to find the last site.

If the sites coincide, there is only one. Otherwise there are exactly two, at some distance $d$ apart. Strip the outer powers of $A$ by inversion. What remains up to scale is one diagonal matrix or $\diag(1,z) A^d\diag(1,z')$. The $00,01,10$ entries recover all ratios since those entries of $A^d$ are positive. This resolves every attachment on the chain including the endpoints.

\paragraph{Two edges needing repair.}
Each contains one path attachment, so no other sites have attachments. Choose a repair edge with an endpoint incident to no other repair edge. Dividing its singleton odds by the other factors gives $M_{10}/M_{00}=f^a(z f^b(0))$ where $a+b=\ell$, $a,b\ge1$. The difference from $f^\ell(0)$ determines the parity of $a$ because $z<1$. Two choices $a<a'$ would have $a'\ge a+2$ and $b\ge3$. Stripping $a$ steps gives at most $(2/3)^2$ in the first choice and at least $1/2$ in the second. Thus $a$ and then $z$ are unique. Repeat for the other edge. This proves recovery.

\sect{Three missing leaves defeat even size counts}
For a graph $G$ write $P(G)=\sum_I x^{|I|}$ over independent sets and let $p_j$ denote this polynomial for a path on $j$ vertices. Thus $p_0=1$, $p_1=1+x$ and $p_j=p_{j-1}+xp_{j-2}$ for $j\ge2$. Consider a tree $Y$ with centre $c$ and arms of lengths $1,2,4$. Join the middle vertex $m$ of $L$--$m$--$R$ to one of two vertices of $Y$ as shown.

See Figure~1 on page 2. The distances among $c,r,m$ are $\{1,1,2\}$ and $\{1,2,3\}$, respectively. Any graph isomorphism must preserve these distances because those three vertices are precisely the vertices of degree three.

Deleting $r_a$ leaves an isolated vertex and a six-vertex path. Deleting $r_b$ leaves a two-vertex path and a five-vertex tree with arms $1,1,2$. Splitting the latter on its centre gives $(1+x)^2p_2+x(1+x)$. Thus the two deletion polynomials agree by a factor exchange:
\[
\begin{aligned}
 P(Y-r_a)&=(1+x)p_6,\\
 P(Y-r_b)&=p_2(1+x)(1+4x+2x^2),\\
 p_6&=(1+2x)(1+4x+2x^2),\qquad p_2=1+2x .
\end{aligned}
\]
The factorization of $p_6$ follows from the recurrence. It also follows by setting $n=3$ in the equivalence of a path of order $2n$ with the disjoint union of a path of order $n-1$ and a cycle of order $n+1$ \cite[Proposition 2.3]{bbc}, credited there to Chism and Zhang.

\sect{Counting observed assignments}
Let $a=P(Y-r_a)=P(Y-r_b)$ and $b=P(Y)$. The preceding factorization and the split on $c$ give
\[
\begin{aligned}
 a&=1+7x+16x^2+14x^3+4x^4,\\
 b&=p_1p_2p_4+xp_0p_1p_3=1+8x+21x^2+21x^3+7x^4.
\end{aligned}
\]
For a fixed assignment on the span, summation over $Y$ contributes $b$ if $m$ is out and $a$ if $m$ is in. We must still account for the weight of $m$ itself. It can be in only when neither labelled leaf is selected. The two trees therefore have the same table.

\begin{center}
\begin{tabular}{cccc}
\toprule
$X_L$ & $X_R$ & Size generating polynomial & Count at $x=1$\\
\midrule
0&0&$b+xa$&100\\
0&1&$xb$&58\\
1&0&$xb$&58\\
1&1&$x^2 b$&58\\
\bottomrule
\end{tabular}\par
\smallskip
{\small Table 1. Each tree has 274 independent sets.}
\end{center}

\paragraph{Any number of labels.}
Start with any subcubic tree with exactly $|S|$ leaves, all labelled. Such trees exist by starting with a single edge and repeatedly replacing a leaf by a cherry. Subdivide one edge once at $m$ and add the edge from $m$ to either $r_a$ or $r_b$ in a fresh copy of $Y$. Again the contribution at $m$ agrees for both states, so each complete assignment on $S$ has the same size generating polynomial. Both orders coincide, the maximum degree is three and precisely three leaves are missing.

An isomorphism fixing $S$ restricts to the common span. Every vertex of the span lies on a path between labelled leaves and is fixed by its distance from one end on that path. In particular $m$ is fixed. The rooted copies of $Y$ cannot be identified since deletion of their roots gives component orders $1,6$ versus $2,5$. This proves the second part of Theorem~\ref{main}.\hfill$\square$

\paragraph{Why precision matters.}
Even without missing leaves, a path with $k$ edges has endpoint law proportional to $A^k$. Normalizing by the sum of its entries gives a sequence converging to a fixed probability table by the Fibonacci recurrence. Distinct lengths thus give arbitrarily close laws. No fixed positive absolute error tolerance can guarantee exact recovery over all orders. Our results concern exact data and give no sample bound.

\sect{When only the labels distinguish the trees}
There is a smaller obstruction if one keeps track of the labels. On the path $L,a,b,c,d,R$ attach a path of two new vertices at $a$ and one new leaf at each of $c,d$. Compare this tree with the same tree after the labels $L,R$ are exchanged. No automorphism exchanges them: the neighbour of $R$ has another pendant leaf and the neighbour of $L$ does not.

\begin{center}
\begin{tikzpicture}[x=1.45cm,y=1.05cm,draw=ink,text=ink,line width=.9pt]
\draw (0,0)--(5,0) (1,0)--(1,2) (3,0)--(3,1) (4,0)--(4,1);
\foreach \i/\name in {0/L,1/a,2/b,3/c,4/d,5/R}{
 \node[below] at (\i,-.06) {$\name$};
 \fill[ink] (\i,0) circle (2.2pt);}
\fill[ink] (1,1) circle (2.2pt);
\foreach \i in {0,5}{\fill[sea] (\i,0) circle (3.3pt);}
\foreach \x/\y in {1/2,3/1,4/1}{\draw[fill=white] (\x,\y) circle (3pt);}
\end{tikzpicture}\par
\small{\textbf{Figure 2.} Only the endpoint labels $L,R$ are exchanged. Open circles mark the three missing leaves. The underlying ten-vertex tree stays fixed.}
\end{center}

Only rows $10$ and $01$ can change when the labels are exchanged. In row $10$, $a$ is forced out and the remaining free vertices form a two-vertex path and a five-vertex tree with arms $1,1,2$ centred at $c$. In row $01$, $d$ is forced out and the free vertices form an isolated vertex and a six-vertex path. The same factorization as in Section~7 gives equality, including the factor $x$ for the chosen endpoint. At one the four entries in order $00,10,01,11$ are $58,42,42,30$.

\paragraph{A finite comparison.}
Restrict to subcubic trees with two ordered observed leaves and at most three missing leaves. Compare the entire table by independent-set size, minimizing the larger order of a colliding pair. In this specific comparison the first collision is at ten, and the first involving nonisomorphic underlying unlabelled trees is at eleven.

The supplied enumeration generates each order from the preceding one by adjoining a leaf at every vertex. Deletion of a leaf proves coverage. Rooted codes consist of a root colour and the sorted list of child codes, which characterize rooted isomorphism by induction. The minimum over roots identifies unlabelled shapes. For ordered labels root at the first and colour the second. For each eligible placement enumerate all subsets and group independent sets by both endpoint bits and size. Within each table compare both types of code. The finite comparison is supplementary and the threshold proof does not require it.

\sect{Computational checks}
\paragraph{Reproducibility.}
The proof of Theorem~\ref{main} does not use the finite search in Section~9. The accompanying rational decoder takes only the labelled occupation moments through order three. On the class in Theorem~\ref{main} every search terminates because the length intervals are ordered within each parity, the site search is finite, and the two-arm products can be enumerated by increasing total length. No running-time claim or rejection procedure for invalid data is intended.

The test constructs all 986 unlabelled trees on two through twelve vertices and considers every subset of up to two missing leaves retaining at least two labels. All 20,991 reconstructions agree with the inputs up to label-preserving isomorphism. The example check separately enumerates all $2^{11}$ subsets of each tree in Figure~1 and compares the size counts for each row of Table~1.

\paragraph{Formal scope.}
In Lean 4.33.1 with Mathlib v4.33.1, \texttt{LeafRecovery.reconstruct} proves the positive implication of Theorem~\ref{main}. The trees can have different vertex sets. The theorem \texttt{Threshold.sharp} constructs the eleven-vertex counterexample with two labels for the uniform law and proves nonisomorphism even after forgetting the labels.

For $h\in\mathbb N$, let $P(h)$ mean that \emph{every} pair of candidates with a common label set of size at least two, at most $h$ missing leaves in each tree and identical $\mathcal D_3$ admits a label-preserving isomorphism. The declaration \texttt{Threshold.exactThreshold} proves
\[
 P(h)\quad\Longleftrightarrow\quad h\le2.
\]
One bad pair refutes $P(h)$ for every $h\ge3$. The stronger construction for each label count, equality by size and the finite minimality comparison are paper or computational results outside this formal claim. The decoder is separate from the Lean proof.

\paragraph{Replay.}
A separate Linux environment was used to check the frozen R26 archive. All 56 project modules were rebuilt and replayed. Replaying \texttt{Statement} with \texttt{--fresh} also succeeded. Appendix~A identifies the precise commits and archived inputs and explains how to reproduce the checks.

\paragraph{Research and review status.}
AI systems conducted the mathematical investigation, developed proofs, drafted the manuscript, wrote the formalization and ran checks, including a separate computational replay. The author has not personally verified the proof and does not claim to have understood it in full. This work has not received human or peer review. Formal checking concerns the encoded statements. It does not establish the accuracy of the exposition or the completeness of the literature search. Priority remains unconfirmed.

\clearpage
\appendix
\section{Reproducing the formal statements}
{\raggedright The 55 original modules are in \texttt{anc/proof/}. The file \texttt{anc/Statement.lean} states \texttt{Contract.sharpThreshold} using a separate definition of the probability as a ratio of finite counts and a separate count of missing leaves. It proves the bridges to the original definitions. The threshold declarations quantify over finite vertex and label types in \texttt{Type 0}. The positive theorem allows arbitrary universe levels.\par}

The printed dependencies of all four named results are exactly the standard Lean axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. The independent run used official release binaries and the Mathlib cache. Of 1,263 external compiled objects, 1,207 matched the original bytes and 56 differed. The pinned sources matched. This was a rebuild of the project, not a source rebuild of the toolchain and all dependencies.

\paragraph{Version record.}
The accompanying files retain the same 56 Lean sources byte for byte. The submission bundles these sources with a new Python driver and a machine-readable record in \texttt{anc/record.json}. The historical ZIP hashes below identify the input and evidence of the independent run. They do not identify the submission ZIP.

\begingroup\small
\begin{verbatim}
Lean 4.33.1
819816b2e0a3bf405af45ae5c7af2491d8f5bee6
Mathlib v4.33.1
0df444a360eaa60ab8c11dca51a86af692955474
Tree-Recovery-R26.zip (SHA-256)
d792012a50c38dde1fec65d153b8df607d1bd193b381ab7d5d92ad20fdf558ff
R26-INDEPENDENT-REPLAY-EVIDENCE.zip (SHA-256)
a70d99a9854ab00003859e639532bf61b3a427efaff7abc72282d28b38d0ce9b
\end{verbatim}
\endgroup
\paragraph{Commands.}
From the extracted source root on Linux with Bash, Git, elan and Python 3.10 or newer, use a clean checkout and its pinned manifest.
\begingroup\small
\begin{verbatim}
set -euo pipefail
p="$PWD/anc/reproduce.py"
python3 -B "$p" --examples
export ELAN_TOOLCHAIN=leanprover/lean4:v4.33.1
elan toolchain install "$ELAN_TOOLCHAIN"
git clone --depth 1 --branch v4.33.1 \
  https://github.com/leanprover-community/mathlib4.git ml
cd ml
mapfile -t files < <(python3 -B "$p" --files)
lake exe cache get "${files[@]}"
python3 -B "$p"
\end{verbatim}
\endgroup
The driver checks hashes and dependency revisions, compiles in a temporary directory, runs \texttt{leanchecker} on each module, then calls \texttt{leanchecker -v --fresh Statement} to replay the imported declarations from an empty environment. Require a zero exit status and inspect the printed statements and axioms.

\end{document}